\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,booktabs,microtype}
\usepackage[letterpaper,hmarginratio=1:1,textwidth=6.08in,textheight=8.78in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={A weakly ample field that is not virtually ample},pdfauthor={}}
\usepackage{bookmark}
\usepackage{enumitem}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.5em,itemsep=3pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\acl}[1]{\overline{#1}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\id}[1]{\texttt{\small\detokenize{#1}}}
\numberwithin{equation}{section}
\begin{document}

\title[Weak ampleness and virtual ampleness]{A weakly ample field that is not virtually ample}
\subjclass[2020]{Primary 12E30. Secondary 12F10, 14G05, 14H25.}
\keywords{Ample fields, large fields, rational points, quadratic extensions,
Fermat quartic, valuation rings}
\begin{abstract}
We construct a countable subfield \(K\) of the complex numbers such
that every geometrically integral \(K\)-curve has infinitely many points
over an extension of degree at most two, while no finite extension of
\(K\) is ample. This answers the first part of Question IV of Bary-Soroker
and Fehm in the negative. For each finite extension \(E/K\) there is
a parameter \(t\in K^\times\) for which all affine \(E\)-points of
\(X^4+t^2Y^4=1\) have \(Y=0\). The construction uses pairs of
independent generic points and a quadratic twist. A valuation argument
proves the required rigidity of the Fermat quartic. We give a Lean~4
formalization of the construction and the separation in terms of
plane equations.
\end{abstract}
\maketitle

\section{Introduction}

A field \(K\) is \emph{ample}, or \emph{large}, if each smooth
geometrically integral curve over \(K\) with a \(K\)-point has infinitely
many \(K\)-points. It is \emph{virtually ample} if some finite extension
is ample. It is \emph{weakly ample} if for each \(K\)-curve \(C\) there is a
finite extension \(L/K\), allowed to depend on \(C\), with \(C(L)\)
infinite. No point on \(C\) is required in advance. By a curve we mean a geometrically integral variety of dimension one,
except in Remark~\ref{rem:arbitrary}.

Bary-Soroker and Fehm \cite[\S5, Question IV]{BF} ask which of the
implications
\[
  \text{ample}\quad\Longrightarrow\quad\text{virtually ample}
  \quad\Longrightarrow\quad\text{weakly ample}
\]
can be reversed. Srinivasan \cite[Theorem 3.7]{S} constructed a non-ample
field with a quadratic extension that is pseudo-algebraically closed.
The following theorem shows that the second implication is also strict.

\begin{theorem}\label{thm:main}
There exists a countable field \(K\subset\C\) with the following properties.
\begin{enumerate}
\item\label{it:points}
For every \(P\in K[X,Y]\) irreducible in \(\C[X,Y]\) with
\(\deg_Y P>0\), there is an extension \(L/K\) in \(\C\) of degree at
most two such that
\[
          \{x\in L:\text{there exists }y\in L\text{ with }P(x,y)=0\}
          \quad\text{is infinite}.
\]
\item\label{it:twist}
For every finite extension \(E/K\), there is some \(t\in K^\times\)
such that
\[
     a,b\in E,\quad a^4+t^2b^4=1\qquad\Longrightarrow\qquad b=0 .
\]
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:main}
There is a weakly ample field of characteristic zero with no ample
finite extension. The extensions witnessing weak ampleness for
geometrically integral curves may all be taken of degree at most two.
\end{corollary}

\begin{proof}
Let \(C\) be a geometrically integral \(K\)-curve. Choose a transcendental
element \(x\) of its function field and a primitive element \(y\) of
\(K(C)/K(x)\). The kernel of \(K[X,Y]\to K[x,y]\) is a height-one
prime, generated by a polynomial \(P\) of positive \(Y\)-degree.
Geometric integrality makes \(P\) absolutely irreducible. Since the two function fields are isomorphic, the plane curve
\(P=0\) and \(C\) have isomorphic nonempty opens with finite complements
\cite[Tag 0BXX]{Stacks}. Hence the extension in
Theorem~\ref{thm:main}\ref{it:points} works for \(C\).

For \(t\ne0\) let \(D_t\) be the affine curve
\begin{equation}\label{eq:quartic}
                   a^4+t^2b^4=1 .
\end{equation}
Its two partial derivatives cannot vanish simultaneously on the curve. Over an algebraic closure,
the polynomial in \(a\) is Eisenstein at any linear factor of
\(1-t^2b^4\), whose roots are simple. Thus \(D_t\) is geometrically
integral. It contains \((1,0)\), and for the choice of \(t\) in
Theorem~\ref{thm:main}\ref{it:twist} it has at most four \(E\)-points.
Consequently \(E\) is not ample.
\end{proof}

In fact, no finite list of finite extensions suffices in
Theorem~\ref{thm:main}\ref{it:points}. Apply part~\ref{it:twist} to
their compositum and take \(P(X,Y)=Y^4+t^2X^4-1\). Over that
compositum the set of first coordinates is exactly \(\{0\}\).

\subsection{The construction}
The use of products to control points on high-genus curves goes back,
in this context, to Jarden and Poonen \cite[\S\S3, 5]{JP} and
Srinivasan \cite[Lemma 3.3]{S}. A pair of conjugate generic points
allows one to add a point over a quadratic extension while controlling
points over the ground field. The difficulty here is to retain control
over \emph{every} finite extension of the final field.

We devote a countable sequence of steps to one polynomial \(P\).
At its start we choose a fresh transcendental element \(u\) and adjoin
only \(t=u^2\). The same \(u\) serves two purposes. Over the quadratic
extension obtained by adjoining \(u\), the successive pairs supply
infinitely many points of \(P=0\). Over the ground field, \(t\) defines
a twist \(D_t\) with few points. We keep this obstruction even after
adjoining all elements algebraic over the field \emph{before} \(t\)
was introduced. This last condition lets us treat finite extensions
that are only specified after the tower has been constructed.

\section{Rigidity for the Fermat quartic}\label{sec:rigidity}

Fix an algebraically closed ambient field \(\Omega\) of characteristic
zero. For \(B\subset\Omega\) write \(\acl B\) for its relative algebraic
closure in \(\Omega\). Products of subfields denote composita in \(\Omega\).
A special case of the rigidity of maps from products to curves of genus
at least two suffices here. We give a field-theoretic proof adapted to
the formalization. It works directly in composita of algebraic closures.

\begin{proposition}\label{prop:rigid}
Let \(k\subset\Omega\) be algebraically closed and let \(x,z\) be
algebraically independent over \(k\). Put
\[
          H=\acl{k(x)},\qquad L=\acl{k(z)},\qquad M=HL .
\]
If \(a,b\in M\) satisfy \(a^4+b^4=1\), then \(a\in H\) or \(a\in L\).
Moreover \(H\cap L=k\).
\end{proposition}

We use additive notation for valuations, allowing arbitrary ordered
value groups. First recall a residue observation. Suppose \(F/k\) has
transcendence degree one, \(k\) is algebraically closed, and a nontrivial
valuation of \(F\) is trivial on \(k\). Its residue field is \(k\).
Indeed, if the residue of \(c\) were transcendental over \(k\), every
nonzero polynomial in \(c\) over \(k\) would have value zero. The
valuation would then be trivial on \(k(c)\) and hence on its algebraic
extension \(F\).

\begin{lemma}\label{lem:valuation}
In the notation of Proposition~\ref{prop:rigid}, let \(\delta\) be a
derivation of \(M\) satisfying \(\delta(H)\subset H\) and
\(\delta(L)=0\). Then \(\delta(V)\subset V\) for every valuation
ring \(V\) of \(M\) containing \(H\).
\end{lemma}

\begin{proof}
We may assume that \(V\ne M\). Let \(\nu\) denote its valuation and
\(\mathfrak m\) its maximal ideal.

\smallskip
\noindent\emph{Case 1. The restriction to \(L\) is nontrivial.}
Each nonzero element of the ring generated by \(H\) and \(L\) can be
written as a sum \(c=\sum_i h_i\ell_i\), where the \(h_i\in H\)
are linearly independent over \(k\) and \(0\ne\ell_i\in L\).
Then
\[
                     \nu(c)=\min_i\nu(\ell_i).
\]
In fact, divide by a term \(\ell_j\) of minimal value. The residues
of \(\ell_i/\ell_j\) lie in \(k\) by the residue observation, and one
of them is \(1\). Since the residue map embeds \(H\), the sum cannot
reduce to zero. Now \(\delta c=\sum_i\delta(h_i)\ell_i\) has value at
least \(\nu(c)\). The quotient rule gives the same inequality in the
fraction field \(M\).

\smallskip
\noindent\emph{Case 2. The restriction to \(L\) is trivial.}
Since \(M/H\) has transcendence degree one, the residue field is \(H\).
Write \(\rho\colon V\to H\) for reduction, identifying the residue
of each element of \(H\) with itself. In particular \(\rho|_L\) is an
embedding. Put
\[
       R=H[L]_{\mathfrak m\cap H[L]},\qquad \pi=z-\rho(z).
\]
We have \(0\ne\pi\in\mathfrak m\), since \(z\) is transcendental over
\(H\). We claim that
\begin{equation}\label{eq:local}
                      R=H+\pi R .
\end{equation}
For \(\ell\in L\), choose \(P\in k[Z,T]\) with
\(P(z,\ell)=0\) and \(P_T(z,\ell)\ne0\), using separability over
\(k(z)\). Here \(P_T\) denotes the partial derivative in \(T\).
Subtract \(P(\rho(z),\rho(\ell))=0\) from the first identity.
Polynomial division of differences gives
\[
         0=\pi A+(\ell-\rho(\ell))B,\qquad A,B\in H[L],
         \qquad \rho(B)=\rho(P_T(z,\ell))\ne0.
\]
Thus \(B\) is a unit of \(R\), so \(\ell-\rho(\ell)\in\pi R\).
The assertion extends to the ring \(H[L]\) and then to fractions
with denominator of nonzero residue, proving \eqref{eq:local}.

We check that division by \(\pi\) cannot continue indefinitely for a
nonzero element of \(R\). On \(H(\pi)\) each value of a nonzero element
is an integral multiple of \(\nu(\pi)>0\). For \(c\in M^\times\)
a polynomial relation over \(H(\pi)\) implies that some two distinct
nonzero terms have the same minimal value. Thus
\(m\nu(c)=n\nu(\pi)\) for integers \(m>0\) and \(n\).
In particular \(\nu(c)<N\nu(\pi)\) for some positive integer \(N\).
By \eqref{eq:local} every nonzero element of \(R\) is therefore a
power of \(\pi\) times a unit of \(R\). As \(M=\operatorname{Frac}R\),
this gives \(V=R\). The derivation preserves \(H[L]\) and its
localization \(R\), as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rigid}]
An element of \(H\cap L\) transcendental over \(k\) would make
both \(x\) and \(z\) algebraic over a common one-variable field,
contrary to independence. This proves the intersection assertion.

The derivation on \(L(x)\) killing \(L\) and sending \(x\) to \(1\)
extends uniquely to \(M\) by separability. Denote it by \(\delta\).
Differentiating minimal polynomials over \(k(x)\) shows that
\(\delta(H)\subset H\). The kernel of \(\delta\) equals \(L\).
Indeed, if a constant \(c\) were transcendental over \(L\), then
\(M\) would be algebraic over \(L(c)\), forcing \(\delta x=0\).

The assertion is immediate if \(ab=0\). Otherwise set
\[
                  q=\frac{\delta a}{b^3}=-\frac{\delta b}{a^3}.
\]
We claim that both \(q\) and \(aq\) belong to every valuation ring
\(V\) of \(M\) containing \(H\). When \(a,b\in V\), one of them
is a unit, so this follows from Lemma~\ref{lem:valuation}. Otherwise
\(\nu(a)=\nu(b)<0\). Put \(r=1/a\) and \(s=b/a\). Then \(r\in V\),
\(s\in V^\times\), and
\[
                q=-\frac{r\,\delta r}{s^3},\qquad
                aq=-\frac{\delta r}{s^3}.
\]
Another application of the lemma proves the claim.

The intersection of these valuation rings is the integral closure of
\(H\) in \(M\) \cite[Tag 00I8]{Stacks}, which equals \(H\). If
\(q\ne0\), then \(a=(aq)/q\in H\). If \(q=0\), then \(a\in L\).
\end{proof}

\section{Adding points in pairs}\label{sec:pairs}

From now on take \(\Omega=\C\). All fields used in the construction
are countable subfields of \(\Omega\). In particular their relative
algebraic closures in \(\Omega\) are countable as well. We may thus
choose finitely many algebraically independent elements over any
field already constructed.

For \(B\subset\Omega\), call a polynomial \(P\in B[X,Y]\)
\emph{admissible} if it is irreducible over \(\Omega\) and has
positive \(Y\)-degree. If \(B\subseteq A\subset\Omega\) and \(x\)
is transcendental over \(A\), then \(P(x,Y)\) is irreducible in
\(A(x)[Y]\) by Gauss's lemma. This also holds with the weaker
hypothesis that \(P\) be irreducible in \(\Omega(X)[Y]\).

\begin{lemma}\label{lem:pair}
Let \(P\in B[X,Y]\) be admissible and suppose that \(u\notin B\)
and \(u^2\in B\). There exists a countable field \(B'\supset B\)
with the following properties.
\begin{enumerate}
\item There are \(x,y\in B'(u)\) with \(P(x,y)=0\) and \(x\notin B(u)\).
\item For each \(B\subseteq E\subseteq\acl B\) with \(u\notin E\),
one has \(u\notin EB'\) and
\begin{equation}\label{eq:preservation}
                  D_t(EB')=D_t(E)\qquad(t\in E^\times).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Put \(k=\acl B\). Choose \(x,z\) algebraically independent over \(k\)
and choose \(y,w\) with \(P(x,y)=P(z,w)=0\). Define
\begin{align}
 S&=k(x,y,z,w),\notag\\
 B'&=B\bigl(x+z,\ u(x-z),\ y+w,\ u(y-w)\bigr).
 \label{eq:pair}
\end{align}
Since \(u\ne0\), adjoining \(u\) recovers both ordered pairs by
addition and subtraction. The element \(x\) is transcendental over
\(k\) and in particular lies outside \(B(u)\).

Fix \(E\) as in (ii). We first show that
\begin{equation}\label{eq:intersection}
                         EB'\cap k=E .
\end{equation}
For each \(\sigma\in\Gal(k/E)\), the element \(\sigma(u)\) is either
\(u\) or \(-u\). In the first case extend \(\sigma\) to \(S\) by
fixing the two ordered pairs. In the second case exchange the pairs.
To justify the extension, first map \(k(x)\) to the rational function
field of the chosen first coordinate, then extend across its ordinate
using irreducibility of the specialized polynomial. The other abscissa
is still transcendental over the field generated by the first pair.
The same argument applies to the second ordinate. Both choices thus
give automorphisms of \(S\). They fix \(EB'\) pointwise by
\eqref{eq:pair}. Every element of \(EB'\cap k\) is therefore fixed
by \(\Gal(k/E)\), proving \eqref{eq:intersection}. In particular
\(u\notin EB'\).

Choose \(\sigma\in\Gal(k/E)\) sending \(u\) to \(-u\), which exists
since \(u\notin E\). Write \(\tau\) for its extension interchanging
the pairs. Suppose that \((a,b)\in D_t(EB')\) and choose \(s\in k\)
with \(s^2=t\). We have
\[
            a^4+(sb)^4=1,\qquad
            a,sb\in S\subseteq\acl{k(x)}\,\acl{k(z)}.
\]
By Proposition~\ref{prop:rigid}, \(a\) is algebraic over \(k(x)\)
or over \(k(z)\). Since \(\tau(a)=a\), \(\tau(k)=k\) and \(\tau\)
interchanges \(x\) and \(z\), both algebraicity statements hold.
Their intersection gives \(a\in k\), and then \(b^4=(1-a^4)/t^2\)
gives \(b\in k\). Now \eqref{eq:intersection} puts both coordinates
in \(E\).
\end{proof}

\begin{remark}
Only the first coordinate is used in the transposition argument.
In particular, the square root \(s\) used to untwist the equation
need not be fixed by \(\tau\). This allows \eqref{eq:preservation}
to be applied with \(t=u^2\) as well as with old parameters.
\end{remark}

\section{A countable construction for one equation}\label{sec:block}

We next explain why a fresh parameter produces an obstruction for
every algebraic extension of the preceding field at once.

\begin{lemma}\label{lem:fresh}
Let \(B\subseteq E\subseteq\acl B\) and let \(u\) be transcendental
over \(\acl B\). Write \(q=u^2\). Then \(u\notin E(q)\), and
\begin{align}
 D_t(E(q))&=D_t(E) &&(t\in E^\times),\label{eq:old}\\
 D_q(E(q))&=\{(a,0):a\in E,\ a^4=1\}.\label{eq:fresh}
\end{align}
\end{lemma}

\begin{proof}
The involution of \(E(u)\) sending \(u\) to \(-u\) fixes \(E(q)\).
Over \(k=\acl B\), every solution of \(a^4+b^4=1\) in \(k(u)\)
is constant. Indeed, a nonconstant solution would give a nonconstant
morphism from \(\PP^1_k\) to the smooth projective Fermat quartic,
which has genus three, contradicting Riemann--Hurwitz. Equivalently,
one can clear denominators and apply the polynomial Fermat theorem
in characteristic zero.

For \(t\in E^\times\) choose \(s\in k\) with \(s^2=t\).
Applying constancy to \((a,sb)\) for \((a,b)\in D_t(E(q))\)
gives \(a,b\in k\cap E(q)=E\), since \(E(q)/E\) is purely
transcendental. For \(t=q\) apply constancy to \((a,ub)\) in
\(k(u)\). The automorphism of \(k(u)\) fixing \(k\) and negating
\(u\) fixes \(b\), so \(ub=-ub\). Thus \(b=0\), proving
\eqref{eq:fresh}.
\end{proof}

\begin{proposition}\label{prop:block}
For any countable \(B\subset\C\) and admissible \(P\in B[X,Y]\)
there exist a countable field \(D\supseteq B\) and \(q\in D^\times\)
such that
\begin{enumerate}
\item\label{it:blockpoints} the equation \(P=0\) has infinitely many
distinct first coordinates over \(D(\sqrt q)\),
\item\label{it:blockold} for every \(B\subseteq E\subseteq\acl B\)
and \(t\in E^\times\), one has \(D_t(ED)=D_t(E)\),
\item\label{it:blockfresh} every \((a,b)\in D_q(\acl B D)\) satisfies
\(b=0\).
\end{enumerate}
\end{proposition}

\begin{proof}
Choose \(u\) transcendental over \(\acl B\), set \(q=u^2\), and put
\(B_0=B(q)\). Apply Lemma~\ref{lem:pair} recursively with the same
\(P\) and \(u\) to obtain \(B_{n+1}\) from \(B_n\). At each step
\(u\notin B_{n+1}\) by taking \(E=B_n\) in that lemma. Set
\(D=\bigcup_n B_n\). This field is countable. The new abscissa in
\(B_{n+1}(u)\) lies outside \(B_n(u)\), which contains all the earlier
abscissas. This proves~\ref{it:blockpoints}.

Now fix any \(B\subseteq E\subseteq\acl B\), including \(E=\acl B\).
Put \(E_n=EB_n\). We have \(E_0=E(q)\) and \(u\notin E_0\) by
Lemma~\ref{lem:fresh}. Since \(E_n\subseteq\acl{B_n}\),
Lemma~\ref{lem:pair} applied over \(B_n\) with auxiliary field \(E_n\)
gives inductively
\[
        u\notin E_{n+1},\qquad
        D_t(E_{n+1})=D_t(E_n)\quad(t\in E_n^\times).
\]
Any pair of elements of \(ED\) lies in some \(E_n\), whence
\[
                  D_t(ED)=D_t(E(q))\qquad(t\in E(q)^\times).
\]
Formula~\eqref{eq:old} gives~\ref{it:blockold}, and
\eqref{eq:fresh} with \(E=\acl B\) gives~\ref{it:blockfresh}.
\end{proof}

\section{Proof of the main theorem}\label{sec:tower}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Start with \(F_0=\Q\). Upon reaching \(F_i\), enumerate the admissible
polynomials over \(F_i\) as \(P_{i,0},P_{i,1},\ldots\). These lists are
countable and nonempty, since \(Y\) is admissible. Fix a bijection
\(\lambda\colon\mathbb N^2\to\mathbb N\) satisfying
\(\lambda(i,j)\ge i\), with indices starting at zero.

At stage \(n=\lambda(i,j)\), apply Proposition~\ref{prop:block}
over \(F_n\) to the polynomial \(P_{i,j}\). This makes sense because
\(F_i\subseteq F_n\) and irreducibility over \(\C\) is unchanged.
Let \(F_{n+1}\) be the field obtained and denote the parameter by \(q_n\).
Set
\[
                          K=\bigcup_{n\ge0}F_n .
\]
All stages are countable, hence so is \(K\).

Any polynomial in part~\ref{it:points} has all its coefficients in some
\(F_i\), so equals \(P_{i,j}\) for some \(j\). At stage \(n=\lambda(i,j)\)
we obtained infinitely many distinct abscissas over
\(F_{n+1}(\sqrt{q_n})\). They remain distinct over \(K(\sqrt{q_n})\),
which proves the first assertion.

For part~\ref{it:twist}, embed a given finite extension \(E/K\) into
\(\C\) over \(K\) and write \(E=K(\theta)\). Take \(i\) so large that
the coefficients of the minimal polynomial of \(\theta\) over \(K\)
belong to \(F_i\). Then \(\theta\in\acl{F_i}\). Put
\[
          G_j=\acl{F_i}F_j\quad (j\ge i+1),\qquad t=q_i .
\]
By Proposition~\ref{prop:block}\ref{it:blockfresh} at stage \(i\),
all points of \(D_t(G_{i+1})\) satisfy \(b=0\).
For \(j\ge i+1\) one has \(F_j\subseteq G_j\subseteq\acl{F_j}\)
and \(t\in G_j^\times\). Thus
Proposition~\ref{prop:block}\ref{it:blockold} at stage \(j\) gives
\[
                D_t(G_{j+1})=D_t(G_jF_{j+1})=D_t(G_j).
\]
Every point over the union is defined at a finite stage, and
\(E\subseteq\acl{F_i}K=\bigcup_{j\ge i+1}G_j\).
The conclusion follows with \(t=q_i\in K^\times\).
\end{proof}

\begin{remark}\label{rem:arbitrary}
If arbitrary curves are allowed in the definition of weak ampleness,
the same \(K\) works. Let \(C\) be such a curve. Over some finite
extension \(A/K\) a nonempty smooth affine open \(U\) of a
one-dimensional reduced geometric component is defined, with a
locally closed immersion into \(C_A\). We can arrange that \(U\) is
geometrically integral. The affine variety \(W=\Res_{A/K}U\) is
geometrically integral of dimension \([A:K]\) by the product description
of restriction of scalars \cite[\S3]{JP}. It contains a geometrically
integral curve over \(K\). For dimension greater than one, take
successive general hyperplane sections of a projective closure,
using Bertini over the infinite field \(K\) and retaining a nonempty
open in \(W\) \cite[Tag 0G4C]{Stacks}.

It follows from Corollary~\ref{cor:main} that \(W(L)\) is infinite
for some \(L/K\) of degree at most two. Since \(A\otimes_K L\) is a
finite product of fields, at least one factor \(M\) has infinitely many
points of \(U\), hence of \(C\). The degree bound of two concerns
geometrically integral curves. The field \(M\) here is only asserted
to be finite over \(K\).
\end{remark}

\section{Formal verification}\label{sec:lean}

The accompanying Lean development proves Theorem~\ref{thm:main}
directly for any uncountable algebraically closed ambient field of
characteristic zero, then specializes to \(\C\). In particular, the
construction of the field, the quartic rigidity argument and the
quantification over all finite extensions are part of the formal proof.
The table gives declaration names relative to the namespace
\id{WeakAmple}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration\\
\midrule
Theorem~\ref{thm:main} & \id{plane_counterexample}\\
Corollary~\ref{cor:main}, plane formulation & \id{counterexample}\\
No common finite extension & \id{separation}\\
Proposition~\ref{prop:rigid} & \id{quartic_pair}, \id{ac_inter}\\
Lemma~\ref{lem:valuation} & \id{preserves_over_factor}\\
Generic irreducibility & \id{Plane.absolute_of_irreducible}\\
Lemma~\ref{lem:pair} & \id{pair_step}\\
Lemma~\ref{lem:fresh} & \id{fresh_twist}, \id{old_twist}\\
Proposition~\ref{prop:block} & \id{build_block}\\
The two conclusions at the limit & \id{schedule}, \id{bad_limit}\\
\bottomrule
\end{tabular}
\end{center}

The type \id{Plane K} is \(K[X][Y]\).
The construction lists polynomials for which \(P(x,Y)\) is irreducible
over \(A(x)\) whenever \(A\) contains the coefficients and \(x\) is
transcendental over \(A\) in the ambient field.
In the file \id{PlaneExample.lean} we prove that an ordinary
irreducible bivariate polynomial over the ambient field with positive
\(Y\)-degree satisfies this condition. The predicate \id{QuadraticSolution}
requires a single intermediate field of degree at most two and
infinitely many distinct first coordinates in that field.

For the intrinsic plane formulation, \id{WeaklyAmple} quantifies over
polynomials of positive \(Y\)-degree irreducible after every field
extension. The predicate \id{Ample} tests whether a zero with nonzero
partial derivative in \(Y\) implies infinitely many first coordinates.
For the obstructing equation the variables are ordered as
\(Y^4+t^2X^4-1=0\). The zero \((0,1)\) has partial derivative \(4\)
in \(Y\), but the only first coordinate is \(0\). The proof in
\id{separation} checks irreducibility over \(\C\) for the same
polynomial. The formal statements use polynomial equations and field extensions.
The translation to abstract curves by birational plane models in
Corollary~\ref{cor:main} and the extension to the broader convention in
Remark~\ref{rem:arbitrary} are outside the formalization.

The project uses Lean~4.34.1 and a fixed revision of mathlib.
The script \id{check.sh} compiles the sources in a fresh directory
and runs \id{leanchecker} on the resulting modules. The axiom reports
for the main declarations list only propositional extensionality,
classical choice and quotient soundness.

\subsection*{Disclosure}
OpenAI Codex was used to develop the construction, write the Lean
formalization and prepare the manuscript.

\end{document}